\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,needspace}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}

\newcommand{\ind}{\mathbf 1}

\usepackage{esint,bm,mathrsfs}

\newcommand{\E}{\mathbb E}

\title[The Critical Aperture for Poisson Maximal Functions]{The Critical Aperture for Poisson Maximal Functions}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\hypersetup{pdftitle={The Critical Aperture for Poisson Maximal Functions},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}

\begin{document}
\begin{abstract}
For $1<p<\infty$ the Euclidean non-tangential Poisson maximal operator of aperture $\alpha$ has dimension-independent $L^p$ bounds exactly when $\alpha^2<p-1$. At equality the norm is at least $c_p d^{1/(4p)}$ in large dimensions, and above equality it grows at least exponentially.
\end{abstract}
\maketitle

\section{Introduction}
Write $v_d=|B(0,1)|$ and set
\[
 P_t f(y)=\frac{\Gamma((d+1)/2)}{\pi^{(d+1)/2}}
 \int_{\R^d}\frac{tf(z)}{(t^2+|y-z|^2)^{(d+1)/2}}\,dz,\qquad
 N_\alpha f(x)=\sup_{t>0,\,|y-x|\le\alpha t}|P_tf(y)|.
\]
Continuity permits the open cone when $\alpha>0$. The vertical maximal theorem for symmetric diffusion semigroups \cite{S} is independent of dimension. For geometric averages, the dependence of maximal estimates on the dimension has been studied for Euclidean balls and more general convex bodies. We refer to \cite{DGM} for this development and the role of Gaussian subordination. Here the averaging kernel stays fixed and the center is allowed to move. At height $t$ the parameter $\alpha$ permits a horizontal displacement of length $\alpha t$. We determine the largest range of these displacements compatible with a uniform strong estimate.

\begin{theorem}
For fixed $1<p<\infty$ and finite apertures $\alpha_d\ge0$,
$\sup_d\|N_{\alpha_d}\|_{p\to p}<\infty$ if and only if
$\limsup_{d\to\infty}\alpha_d<\sqrt{p-1}$.
More precisely, there exist $T_0(p)\ge1$ and $c_p>0$ such that, for every $d$ and $\alpha\ge0$, if we set
$T=\min(\sqrt d,|p-1-\alpha^2|^{-1})$, interpreting $1/0=\infty$, then
we have $\|N_\alpha\|_{p\to p}\ge c_pT^{1/(2p)}$ whenever $T\ge T_0(p)$.
For fixed $\alpha^2>p-1$ it is at least $\exp(c_{p,\alpha}d)$ for large $d$.
\end{theorem}

In particular, a fixed aperture gives a uniform bound exactly for $\alpha^2<p-1$. Equality is delicate because the first-order gain in the radial phase vanishes. The lower bound will come from a power function on a thin annulus. Its image remains large over a wider range of radii. Keeping track of both widths also covers apertures approaching the boundary from below.

\section{A joint change of measure}
For $H_s=e^{s\Delta}$ the subordination identity reads
\begin{equation}\label{subordinate}
 P_t=\int_0^\infty H_s k_t(s)\,ds,\qquad
 k_t(s)=\frac{t}{2\sqrt\pi}s^{-3/2}\exp\left(-\frac{t^2}{4s}\right).
\end{equation}
The kernel $k_t$ integrates to one by the substitution $u=t^2/(4s)$. For the kernel calculation put $A=t^2+|x-z|^2$. The heat density multiplied by $k_t$ gives
\[
\begin{aligned}
 \int_0^\infty (4\pi s)^{-d/2} e^{-|x-z|^2/(4s)}k_t(s)\,ds
 &=\frac{t}{2\sqrt\pi(4\pi)^{d/2}}
 \int_0^\infty s^{-(d+3)/2}e^{-A/(4s)}\,ds\\
 &=\frac{t\Gamma((d+1)/2)}{\pi^{(d+1)/2} A^{(d+1)/2}}.
\end{aligned}
\]
Indeed the substitution $v=A/(4s)$ contributes $(4/A)^{(d+1)/2}v^{(d-1)/2}\,dv$ after reversing the limits. This also fixes the variance $2s$ in the conditional Gaussian law.

\subsection{The cost of translating the center}
Suppose $\alpha^2<p-1$. Choose $1+\alpha^2<a<p$, $a'=a/(a-1)$ and $c>0$ small enough that
$D=a'-(a'-1)c^2-a'(a'-1)\alpha^2>0$.
Such a $c$ exists because $a'-(a'-1)a'\alpha^2=a'(1-\alpha^2/(a-1))>0$.
Compare the law of $(s,z)$ with density $k_t$ in time and conditional law $N(y,2sI)$ to that with density $k_{ct}$ and conditional law $N(x,2sI)$. For $h=y-x$ the spatial likelihood ratio is
$\exp(h\cdot(z-x)/(2s)-|h|^2/(4s))$.
For $G=z-x\sim N(0,2sI)$, $\E e^{\xi\cdot G}=e^{s|\xi|^2}$. At $\xi=a'h/(2s)$ this gives
\[
 \E\exp\left(\frac{a'h\cdot G}{2s}-\frac{a'|h|^2}{4s}\right)
 =\exp\left(\frac{((a')^2-a')|h|^2}{4s}\right).
\]
The time contribution to the joint moment is
\[
 k_t(s)^{a'}k_{ct}(s)^{1-a'}
 =\frac{tc^{1-a'}}{2\sqrt\pi}s^{-3/2}
 \exp\left(-\frac{(a'-(a'-1)c^2)t^2}{4s}\right).
\]
Thus for $|h|\le\alpha t$ the full moment is bounded by
\[
 \frac{tc^{1-a'}}{2\sqrt\pi}\int_0^\infty s^{-3/2}e^{-Dt^2/(4s)}\,ds
 =c^{1-a'}/\sqrt D.
\]
Here $u=Dt^2/(4s)$ changes the integral without the prefactor into
\[
 \frac{2}{t\sqrt D}\int_0^\infty u^{-1/2}e^{-u}\,du
 =\frac{2\sqrt\pi}{t\sqrt D}.
\]
H\"older's inequality on the joint space of $s$ and $z$ now gives
\[|P_tf(y)|\le(c^{1-a'}/\sqrt D)^{1/a'}(P_{ct}|f|^a(x))^{1/a}.\]

\subsection{The vertical estimate}
For $g\ge0$ put $F(s)=\int_0^sH_vg(x)\,dv$ and $A^*g(x)=\sup_{s>0}F(s)/s$. The product $sk_t(s)$ vanishes at zero and infinity. Where $A^*g$ is finite, integration by parts in \eqref{subordinate} yields
\[
 P_tg(x)=-\int_0^\infty F(s)k_t'(s)\,ds
 \le A^*g(x)\int_0^\infty s|k_t'(s)|\,ds .
\]
Logarithmic differentiation gives $sk_t'(s)=k_t(s)(-3/2+t^2/(4s))$. Under the substitution above, $k_t(s)\,ds$ becomes the gamma probability density $u^{-1/2}e^{-u}/\sqrt\pi$ with the limits reversed. Hence
\[
 \int_0^\infty s|k_t'(s)|\,ds\le\frac32+\frac{\Gamma(3/2)}{\Gamma(1/2)}=2.
\]
Apply the maximal ergodic theorem to $g=|f|^a$ at $b=p/a>1$. For each allowed $y$ the comparison on the joint space uses the same base point $x$. Hence the supremum over $y$ costs no covering factor. With $C=(c^{1-a'}/\sqrt D)^{1/a'}$, the vertical bound gives
\[
 N_\alpha f(x)^a\le C^a\sup_{t>0}P_{ct}g(x)\le 2C^a A^*g(x).
\]
Since $\|g\|_b=\|f\|_p^a$ and $\|(N_\alpha f)^a\|_b=\|N_\alpha f\|_p^a$, taking $a$th roots proves
\[
 \|N_\alpha f\|_p\le
 (c^{1-a'}/\sqrt D)^{1/a'}(2b/(b-1))^{1/a}\|f\|_p.
\]
The same bound works for all smaller apertures. For a fixed dimension, finite exceptional apertures are harmless since $t^2+|x-z|^2\le(2+2\alpha^2)(t^2+|y-z|^2)$ in the cone.

\section{An exact shell calculation}
For radial $f$, polar integration with $u$ the first coordinate of a unit vector gives for $d\ge2$
\[
 P_t f(be_1)=\frac{(d-1)t}{\pi}\int_0^\infty f(\rho)\rho^{d-1}
 \int_{-1}^1\frac{(1-u^2)^{(d-3)/2}}{D(\rho,u)^{(d+1)/2}}\,du\,d\rho,
 \quad D=t^2+b^2+\rho^2-2b\rho u.
\]
The coefficient follows by multiplying the Poisson constant by $|S^{d-2}|=2\pi^{(d-1)/2}/\Gamma((d-1)/2)$. The power of $1-u^2$ is the surface Jacobian for the first coordinate.

For $x=re_1$, $r>1$, choose
\[
 s=\frac{r^2+\alpha^2}{1+\alpha^2},\quad b=s/r,\quad
 t=\alpha(s-1)/r,\quad u_*=1/r .
\]
To motivate the choice, at radius one write $t^2+b^2+1=s+b^2/s$, taking the larger root $s>1$. Then $t^2+(1-1/s)b^2=s-1$. Cauchy--Schwarz implies
\[
 r^2\le(b+\alpha t)^2\le(s-1)\left(\frac{s}{s-1}+\alpha^2\right)
 =(1+\alpha^2)s-\alpha^2 .
\]
The displayed choice attains equality and minimizes $s$ among admissible centers on this ray. Direct substitution gives $r-b=\alpha t$ and $D(1,u)=s(1-u^2+(u-u_*)^2)$.
For the input $\rho^{-d/p}$ restricted to an annulus about one, multiplying the output by $r^{d/p}$ gives integrand
\[
 \frac{(d-1)t}{\pi\rho(1-u^2)^{3/2}\sqrt D}\exp(dG),\quad
 G=\frac{\log r}{p}+(1-1/p)\log\rho+\tfrac12\log\frac{1-u^2}{D}.
\]
At $(1,u_*)$ this phase is $\log(r)/p-\tfrac12\log s$. Its derivative in $r$ at one is $1/p-1/(1+\alpha^2)$. Above the threshold this is positive. Choose a fixed closed interval of radii strictly above one on which the phase stays positive. By compactness it remains bounded below by a positive constant in fixed small rectangles about the indicated points. Use a fixed annulus containing their radial ranges. Integrating first over the rectangles and then in $r$ against $d\,v_d\,dr/r$ (the factor $r^{-d}$ in the $p$th power cancels $r^d$ in the radial volume element) proves the exponential lower bound since the input has $p$th power norm comparable to $d v_d$.

\section{The critical annulus}
Assume $T\ge T_0(p)$, so $d\ge T^2$ and $|p-1-\alpha^2|\le1/T$. Thus $\alpha$ stays in a compact subinterval of $(0,\infty)$ depending only on $p$. Write $\delta=|p-1-\alpha^2|$ and let
$f_d(\rho)=\rho^{-d/p}\ind_{\{|\rho-1|\le\sqrt T/d\}}$.
Then $\|f_d\|_p^p\asymp v_d\sqrt T$. Take $r=1+\epsilon$ with
$d^{-1}\le\epsilon\le cT/d$. Restrict both $|\rho-1|$ and $|u-u_*|$ to at most $w=\kappa\sqrt{\epsilon/d}$ for small fixed $c,\kappa>0$. Indeed $w\le\kappa\sqrt{cT}/d$ and $w\le\kappa\epsilon$ since $d\epsilon\ge1$. Taking $\kappa<1/4$ and $c<1$ puts the rectangle inside the annulus and the angular domain because $1-u_*=\epsilon/(1+\epsilon)$. On this rectangle
\[
 1-u^2\asymp\epsilon,\quad t\asymp_p\epsilon,\quad
 |\rho-bu|\lesssim_p\epsilon,\qquad D\asymp_p\epsilon .
\]
Indeed $w\le\kappa\epsilon$ and $D-D(1,u)=2(1-bu)(\rho-1)+(\rho-1)^2$. The prefactor is at least $c_p d/\epsilon$.

The central phase is bounded below by $-C_p(\delta\epsilon+\epsilon^2)$ by Taylor's formula. The loss at $\rho=1$ is exactly $\frac12\log(1+(u-u_*)^2/(1-u^2))$. Moreover
\[
 \partial_\rho G=(1-1/p)/\rho-(\rho-bu)/D,\qquad
 \partial_\rho G(1,u_*)=1-1/p-\frac{\alpha^2}{(1+\alpha^2)s}.
\]
The derivative at the central point is $O_p(\delta+\epsilon)$ because $s=1+O_p(\epsilon)$. In detail,
\[
 \partial_u\partial_\rho G=\frac{bD-2b\rho(\rho-bu)}{D^2},\qquad
 \partial_\rho^2G=-\frac{1-1/p}{\rho^2}-\frac{D-2(\rho-bu)^2}{D^2}.
\]
It follows that both $\partial_u\partial_\rho G$ and $\partial_\rho^2G$ are $O_p(1/\epsilon)$ throughout the rectangle. Consequently
\[
 dG\ge-C_p d\big(\delta\epsilon+\epsilon^2+(\delta+\epsilon)w+w^2/\epsilon\big)\ge-C'_p
\]
where the five contributions are bounded separately as follows:
\[
 \begin{aligned}
 d\delta\epsilon&\le c\delta T\le c,&d\epsilon^2&\le c^2T^2/d\le c^2,\\
 d\delta w&\le\kappa\sqrt c\,\delta\sqrt T\le\kappa\sqrt c,&
 d\epsilon w&\le\kappa c^{3/2}T^{3/2}/d\le\kappa c^{3/2},\\
 dw^2/\epsilon&=\kappa^2 .
 \end{aligned}
\] The area $4w^2$ cancels the prefactor. Thus $N_\alpha f_d(re_1)\gtrsim_p r^{-d/p}$ throughout the chosen interval. In particular, increasing $T_0(p)$ so that $cT\ge2$,
\[
 \|N_\alpha f_d\|_p^p\gtrsim_p d\,v_d\int_{1+1/d}^{1+cT/d}\frac{dr}{r}
 \gtrsim_p v_d T.
\]
Dividing by the input norm to the $p$th power and taking roots gives $c_p T^{1/(2p)}$. At equality $T=\sqrt d$, giving $c_p d^{1/(4p)}$. Every sequence approaching the threshold therefore loses uniform boundedness, and any sequence exceeding it by a fixed amount along a subsequence is covered by monotonicity. This proves the theorem.\qed

\Needspace{12\baselineskip}
\section*{Lean formalization}
Lean 4 source files associated with this paper are available in the
\href{https://github.com/alizeisnotalice/PTZ-Lean/tree/main/Papers/the-critical-aperture-for-poisson-maximal-functions}{PTZ Lean repository}. The files include auxiliary results and results stated under explicit hypotheses. Their coverage of the theorems in this paper has not been independently verified, and a complete formal verification of the paper is not claimed.

\section*{Declaration of AI use}
The authors used OpenAI Codex for mathematical reasoning, proof development, literature searches, drafting, revision and \LaTeX{} typesetting. In particular, Codex assisted with the subordination integral and the change of measure for translated Poisson kernels. The authors take full responsibility for the content of this paper.

\end{document}